\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,booktabs}
\usepackage[top=0.78in,bottom=0.78in,left=0.85in,right=0.85in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={},pdfauthor={},pdfsubject={},pdfkeywords={},pdfcreator={},pdfproducer={}}
\pdftrailerid{}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\NAND}{\operatorname{NAND}}
\newcommand{\Prb}{\mathbb P}
\newcommand{\E}{\mathbb E}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\title[Von Neumann's ``Obvious'' Claim About Memory Is False]{VON NEUMANN'S ``OBVIOUS'' CLAIM ABOUT MEMORY IS FALSE}
\makeatletter
\def\@settitle{\begin{center}
{\normalfont\bfseries\@title\par}
\vspace{5pt}
{\normalfont\itshape How Two Copies of a Signal Can Behave Like One\par}
\end{center}}
\makeatother
\author{C. M. HONG}
\address{Orchestration AI, Inc.}
\date{January 1, 2027}
\begin{document}
\begin{abstract}
In 1956 John von Neumann proposed a fixed rotation of binary labels to keep a memory reliable when its gates fail at random. He wrote that its validity was ``obviously'' independent of how the labels were assigned to wires. We prove this claim false. At his gate error rate of $0.5\%$ and error threshold of $7\%$, one admissible family sends both copies of nearly every signal to the same gate. No width then achieves arbitrarily high reliability. Another labeling of the same rotation meets his requirement when the memory is read every second step. A width of order $\log(s/\eta)$ keeps the failure probability at most $\eta$ through $s$ steps for $0<\eta\le1/2$. A computer-assisted proof shows that his suggested coefficient of 500 suffices for up to 100 NAND steps. Even for six steps, no coefficient below 110 works for all sufficiently small $\eta$. Whether 500 suffices for general labelings at all times remains open. For every fixed wiring of his three-layer NAND circuit with 20,000 gates per layer, some pair of valid inputs yields a valid encoding of the correct output with probability below $2.01\times10^{-14}$.
\end{abstract}
\maketitle
\section{The historical assertion and its scope}
Von Neumann's \emph{Probabilistic Logics and the Synthesis of Reliable Organisms from Unreliable Components} \cite{vN}, based on 1952 lectures and published in 1956, develops a method of multiplexing unreliable two-input Sheffer (NAND) gates. The logical signal is encoded by a bundle of physical binary wires; the intended values are represented by excitation densities close to zero or one. In Section 10, the restoring and executive-plus-restoring structures use line permutations to redistribute duplicated signals. Section 10.7 summarizes the design at independent malfunction probability $\epsilon=0.005$, intended one densities above 93\%, and intended zero densities below 7\%.

In Section 11.2, pp.~89--90, von Neumann considers a recurrent realization of Fig.~35, with its outputs fed into its inputs. The proposed goal is a bundle size of order $\log(s/\eta)$ for a time horizon $s$ and arbitrary target failure probability $\eta$ (p.~89 uses $1-\delta$ for the success target, while $\eta$ is the quantified tolerance in the width bound; we read these in their intended common role). The deterministic permutation proposed in equations (28)--(30), p.~90, is induced by
\begin{equation}\label{eq:rotation}
 R(d_1,\ldots,d_\ell)=(d_\ell,d_1,\ldots,d_{\ell-1})
\end{equation}
on $2^\ell$ binary words. The correspondence between integer wire labels and binary words is chosen to agree in parity with the sum of the word's digits. He explicitly writes:
\begin{quote}
\textquotedblleft Obviously, the validity of our assertion is independent of the choice of the correspondence (28).\textquotedblright
\end{quote}
Von Neumann calls the proposal a \textquotedblleft surmise\textquotedblright. Pippenger \cite[p.~316]{Pipp} writes that von Neumann \textquotedblleft conjectured\textquotedblright\ the permutation would work and describes the suggestion as \textquotedblleft vague enough to evade definitive refutation\textquotedblright. Pippenger calls the operation a reversal, whereas equation (30) specifies a cyclic rotation. Can a change of correspondence alone determine whether arbitrary accuracy is attainable at each fixed horizon? Can it also determine whether logarithmic width suffices? Corollaries~\ref{cor:dependence} and~\ref{cor:target} answer yes at $\epsilon=0.005$ under the readout convention below. Theorem~\ref{thm:rate} proves the logarithmic order, and Theorem~\ref{thm:500} gives the numerical constant suggested on p.~89 for bounded horizons.

We index physical gates by $j\in[n]=\{1,\ldots,n\}$, each with two duplicated output branches. Thus there are $2n=2^\ell$ permuted wire labels and $n=2^{\ell-1}$ gates. This distinguishes the size of the permuted bundle of duplicated wires from the size of the unduplicated bundle; the original uses $N$ in both descriptions. The two branches of gate $j$ carry labels $2j$ and $2j-1$. An admissible correspondence assigns even-weight words to even-numbered wires and odd-weight words to odd-numbered wires. A parity-preserving permutation is consequently a pair of permutations on the $n$ gates, one for each branch.

Writing $L$ for the bijection in (28), the map in (29) induced by (30) and the sufficient parity convention on p.~90 read
\[
 L:[2n]\longrightarrow\{0,1\}^{\ell},\qquad
 U=L^{-1}RL,\qquad i\equiv\sum_{\lambda=1}^{\ell}L(i)_\lambda\pmod 2 .
\]
The passage gives no further restriction on this bijection. Our physical indexing follows Fig.~35 and Sections 10.3 and 11.2. Output $j$ feeds back to input $j$, which splits into positions $2j-1,2j$ before $U$. After $U$, positions $2i-1,2i$ supply gate $i$. Relabeling the two parity classes separately can change which signals meet at that gate.

We assume the independent output-flip model: each NAND output is flipped with probability $\epsilon\in(0,1/2)$, independently at every gate and step. Since the unobstructed NAND memory alternates its ideal value, correctness is measured relative to that phase; at even elapsed times it agrees with the initial value. Page~89 asks for the original bit at the readout. Taken literally at every single NAND step this fails even without noise at step one. We therefore read the original bit every two steps, or equivalently account for the known phase at intermediate times. Replacing $s$ by $2s$ preserves the logarithmic order, and the negative result already uses even times. We count an error if more than a fraction $\Delta$ of the bundle disagrees with the ideal value. This is a conservative failure event even when the encoding rule excludes the threshold itself.

\section{The memory counterexample}
\subsection{Odd word lengths}
Let $E_\ell$ and $O_\ell$ denote even- and odd-weight binary words, respectively. Each contains $n$ words. The complement $c(w)$ of a word $w$ is obtained by flipping every bit. It satisfies
\[
 |c(w)|=\ell-|w|,\qquad R(c(w))=c(R(w)).
\]
For odd $\ell$, $c:E_\ell\to O_\ell$ is a bijection. Enumerate $E_\ell$ as $w_1,\ldots,w_n$ in any order. Label the two branches of gate $j$ by $w_j$ and $c(w_j)$, assigning them to its even and odd physical labels, respectively. This is a valid correspondence in the sense of p.~90.

Writing $R(w_j)=w_{\pi(j)}$, with $\pi$ a permutation, we have $R(c(w_j))=c(w_{\pi(j)})$. Hence both copies of the output from gate $j$ feed gate $\pi(j)$. They are not independent samples of the preceding bundle.

\begin{lemma}[Permutation of noisy inverters]\label{lem:inverter}
Suppose a set $J$ of gates is closed under the wiring and both branches from each $j\in J$ feed the same gate $\pi(j)\in J$, where $\pi$ is a permutation of $J$. From an initially homogeneous ideal state, the phase-error indicators on $J$ after $s$ steps are independent Bernoulli variables of parameter
\begin{equation}\label{eq:prob}
 q_s=\frac{1-(1-2\epsilon)^s}{2}.
\end{equation}
\end{lemma}
\begin{proof}
With $X_j(s)$ the actual output and $B_s$ the ideal bit, $B_{s+1}=1-B_s$. Let $Z_j(s+1)$ be the independent output-flip indicator. Since $\NAND(b,b)=1-b$,
\[
 X_{\pi(j)}(s+1)=(1-X_j(s))\oplus Z_{\pi(j)}(s+1).
\]
Here $\oplus$ is XOR. The phase-error bits $D_j(s)=X_j(s)\oplus B_s$ satisfy
\[
 D_{\pi(j)}(s+1)=D_j(s)\oplus Z_{\pi(j)}(s+1).
\]
Initially all $D_j(0)=0$. At each step, a permutation of independent Bernoulli variables remains independent; XOR with the new independent flip variables preserves independence across coordinates. The marginal recurrence is $q_{s+1}=\epsilon+(1-2\epsilon)q_s$, with $q_0=0$. Solving it gives \eqref{eq:prob}.
\end{proof}
For odd lengths all gates belong to $J$. If $q_s>\Delta$, increasing width makes threshold failure more, rather than less, certain by concentration.

\subsection{The same rotation, different reliability}
The counterexample above is more than an unsuccessful choice of labels. Actual finite-width reliability depends on the labeling. At $\ell=3$, there are four words of each parity: a fixed word and a three-cycle. On gates $0,1,2,3$ label the even branches so that the rotation induces $p=(1\ 2\ 3)$, fixing gate $0$. One may label odd branches as in the complement construction to induce $q=p$. Alternatively, reverse the ordering of the three odd-cycle representatives, so that $q=p^{-1}$. Both choices obey von Neumann's parity condition.

Start with all outputs equal to one, so the ideal outputs at the first and second steps are zero and one. Couple the first-step flips for the two wirings, and let $h$ count flips in gates $1,2,3$. In the first wiring, exactly $h$ of these gates have erroneous outputs immediately before the second-step flips. In the second wiring each of the three unordered pairs of distinct first-step bits supplies one NAND; the erroneous count is $\binom h2$. For $h=0,1,2,3$, this is respectively $0,0,1,3$, never exceeding $h$ and strictly smaller when $h=1$ or $2$. Gate $0$ behaves identically for both wirings.

Conditional on a pre-flip erroneous count $u$ out of four, the probability of a completely correct second output is $\epsilon^u(1-\epsilon)^{4-u}$, strictly decreasing in $u$ for $0<\epsilon<1/2$. Since $h=1$ or $2$ has positive probability, the alternative labeling has a strictly greater probability of no errors at time two. With $\Delta=0.07$ and $n=4$, this is exactly the threshold-success event. Consequently two admissible correspondences give different success probabilities for one and the same word rotation. Explicitly the difference between the alternative and paired success probabilities is
\[
 3\epsilon(1-\epsilon)^2(1-2\epsilon)\big((1-\epsilon)^2+\epsilon^2\big)^2>0,
\]
obtained by summing the contributions from $h=1,2$ and multiplying by the survival probability of gate $0$. Section~\ref{sec:good} turns this finite difference into an asymptotic one.

\subsection{Even word lengths}
We construct a correspondence at every even length as well. The rotation $R$ preserves weight parity. Call a word \emph{full-period} if its orbit has size $\ell$. Let $B_\ell$ count the words that are not full-period. A non-full-period word has period a proper divisor of $\ell$, hence at most $\lfloor\ell/2\rfloor$. A word of period $d$ is specified by its first $d$ bits, so
\begin{equation}\label{eq:short}
 B_\ell\le \sum_{d=1}^{\lfloor\ell/2\rfloor}2^d
 =2^{\lfloor\ell/2\rfloor+1}-2.
\end{equation}
Among the even-weight words, the full-period orbits are disjoint cycles of length $\ell$; the same holds among odd-weight words. Pair as many even cycles with odd cycles as possible. Within each paired pair of cycles, choose a representative from each, then match the successive rotated words position by position. Use each such even/odd pair as the two branch labels of one physical gate. Finish by pairing the remaining even and odd words arbitrarily. This yields an admissible correspondence.

If the counts of short-period even and odd words are $B_E$ and $B_O$, the number of matched gates is
\begin{equation}\label{eq:matched}
 m=\min(n-B_E,n-B_O)\ge n-B_\ell.
\end{equation}
All matched gates form a closed subsystem: both branches of each matched gate travel together to the next matched gate in the paired rotation cycles. Thus Lemma~\ref{lem:inverter} applies to these $m$ gates; $m/n\to1$ as the even word length tends to infinity by \eqref{eq:short}.

For even $\ell\ge6$, the bound in \eqref{eq:short} is less than $n/2=2^{\ell-2}$, so at least half the gates are matched. At $\ell=4$, the even orbit of $0011$ has length four and can be paired with the odd orbit of $0001$, matching four of eight gates. At $\ell=2$ any admissible correspondence suffices for the finite-width bound below.

\begin{theorem}[A family that fails at every width]\label{thm:family}
There is a family of admissible correspondences for the cyclic rotation \eqref{eq:rotation}, one for each $\ell\ge1$, such that for every $\epsilon\in(0,1/2)$ and $\Delta\in(0,1/2)$ there are an even time $s$ and a constant $\eta_*>0$ for which, at every width in the family,
\[
 \Prb\{\text{phase-error fraction at time }s>\Delta\}\ge\eta_*.
\]
For this fixed time the failure probability tends to $1$ as $\ell\to\infty$. Thus the family cannot meet arbitrarily small failure targets by any choice of width, not merely logarithmic width.
\end{theorem}
\begin{proof}
Use the odd-length complement pairing and the even-length orbit matching constructed above. Choose even $s$ with $q_s>\Delta$, possible because $q_s\to1/2$. If $Y$ is the number of errors among the $m$ matched gates, Lemma~\ref{lem:inverter} gives $Y\sim\operatorname{Bin}(m,q_s)$. The full error count is at least $Y$. For odd lengths $m=n$, and for even lengths $m/n\to1$. Consequently $Y/n\to q_s$ in probability as $\ell\to\infty$: its mean tends to $q_s$, and its variance is $mq_s(1-q_s)/n^2\le1/(4n)$. Hence for all sufficiently large widths the failure probability is at least $1/2$ and tends to one.

Only finitely many widths remain. For each fixed width and any history through step $s-1$, the independent final-step flips make all gates erroneous with conditional probability at least $\epsilon^n$: each gate needs either a flip or no flip, each of probability at least $\epsilon$. This event is a threshold failure. Take the minimum of $1/2$ and these finitely many positive lower bounds.
\end{proof}

\begin{corollary}[Von Neumann's numerical regime]\label{cor:memory}
At $\epsilon=1/200$, $\Delta=7/100$ and $s=100$, the constructed family has failure probability at least $0.009975$ at every width, and the failure probability tends to one as width grows.
\end{corollary}
\begin{proof}
Equation \eqref{eq:prob} gives $q_{100}=(1-(99/100)^{100})/2=0.31698382936\ldots$. For $\ell=1$ the complement pairing gives $m=n=1$. Except for $\ell=2$, the matched fraction is at least $1/2$. If $F$ denotes the total error fraction, $0\le F\le1$ and $\E F\ge q_{100}/2$. Using $\E F\le \Delta+(1-\Delta)\Prb(F>\Delta)$ gives
\[
 \Prb(F>0.07)\ge\frac{q_{100}/2-0.07}{0.93}
 =0.0951525964\ldots >0.095.
\]
For $\ell=2$ there are two gates, so one error is a failure. Conditional on the preceding state, the probability both outputs are correct is at most $(1-\epsilon)^2$ by independence. Failure probability is at least $1-(199/200)^2=0.009975$. The asymptotic claim follows from Theorem~\ref{thm:family}.
\end{proof}
For the odd-length family the first integer $s$ for which the \emph{mean} error fraction exceeds 7\% is 16, since $q_{15}=0.06997082268\ldots$ and $q_{16}=0.07427111445\ldots$. The exact finite-width probability of strict threshold failure in this case is the binomial tail
\[
 \sum_{j=\lfloor n\Delta\rfloor+1}^n\binom njq_s^j(1-q_s)^{n-j}.
\]

\subsection{The same rotation with reliable labels}\label{sec:good}
Theorem~\ref{thm:family} exhibits labels for which the rotation fails. We now show that other
admissible labels make the same rotation reliable at every fixed time.

An admissible correspondence is a pair of bijections $\alpha\colon[n]\to E_\ell$ and
$\beta\colon[n]\to O_\ell$, giving the words on the even and odd branches of each gate.
The two branch permutations induced by $R$ are
\[
 p=\alpha^{-1}R\alpha,\qquad q=\beta^{-1}R\beta .
\]
At each step gate $i$ receives the previous outputs of gates $p^{-1}(i)$ and $q^{-1}(i)$.
The \emph{history} of $i$ to depth $s$ is the binary tree with root $i$ in which every
gate $x$ at depth less than $s$ has children $p^{-1}(x)$ and $q^{-1}(x)$. It has
$M=2^{s+1}-1$ nodes.

\begin{lemma}[Histories rarely collide]\label{lem:histories}
Let $\alpha,\beta$ be independent uniform random bijections and fix distinct gates $i,k$.
For every $s\ge1$, the $2M$ nodes in the two histories to depth $s$ are distinct gates
except with probability at most $C_s/n$, where $C_s=32(2s+3)4^s$.
\end{lemma}

\begin{proof}
If $n<4M$ then $C_s/n>1$ and there is nothing to prove. Let $n\ge4M$. Build the two trees
one child at a time, parents before children, revealing values of $\alpha$ and $\beta$
only when needed. We stop at the first bad start or collision, so at most $2M$ gates have been
visited, and every gate with a revealed value of $\alpha$ has been visited.

To find the child $p^{-1}(x)=\alpha^{-1}(R^{-1}\alpha(x))$ we make two reveals.

\emph{The word $\alpha(x)$.} If $x$ was itself reached as a $p$-child, this word is known.
Otherwise it is uniform on the unrevealed words of $E_\ell$, of which there are at least
$n-2M$. Call such a word a \emph{start}. Declare a new start $f$ bad if its period under
$R$ is at most $s$, or if $f=R^{j}f'$ for an earlier start $f'$ and some $|j|\le s$.
A word of period $d$ is determined by $d$ bits, so at most
$\sum_{d\le s}2^d<2^{s+1}\le 2M$ words have period at most $s$. There are at most $2M$
starts, so at most $2M(2s+1)$ words are excluded by the second condition.

\emph{The gate $\alpha^{-1}(w)$, where $w=R^{-1}\alpha(x)$.} Every revealed word has the form
$R^{-j}f$ with $f$ a start and $0\le j\le s$. If no start is bad, the segments
$\{R^{-j}f:0\le j\le s\}$ of different starts are disjoint and each has $s+1$ distinct
words. Within each segment the exposed words form a prefix, because each parent has only one $p$-child and is expanded once. When this edge is queried the prefix ends at $\alpha(x)$. Hence $w$ is unrevealed, and $\alpha^{-1}(w)$ is uniform on the gates whose
$\alpha$-value is unrevealed, of which there are at least $n-2M$. At most $2M$ gates have
been visited, so at most $2M$ choices cause a collision.

Each $p$-child thus creates a bad start or a collision with conditional probability at most
\[
 \frac{2M+2M(2s+1)+2M}{n-2M}=\frac{2M(2s+3)}{n-2M}\le\frac{4M(2s+3)}{n}.
\]
The same bound holds for $q$-children, using $\beta$ and $O_\ell$. Fewer than $2M$ children
are revealed in all. The total probability is at most $8M^2(2s+3)/n\le C_s/n$, since
$M<2^{s+1}$.
\end{proof}

\begin{theorem}[Reliable labels for the same rotation]\label{thm:goodlabels}
At each width $n=2^{\ell-1}$ one can choose a single admissible correspondence for \eqref{eq:rotation} with the following property. For both homogeneous initial states, all $0<\epsilon\le1/200$ and all $s\ge1$, the phase-error fraction $F_s$ satisfies
\begin{equation}\label{eq:strong}
 n\ge250C_s\quad\Longrightarrow\quad
 \Prb(F_s>0.07)\le\exp\left(-\frac{3n}{200(4^s-1)}\right).
\end{equation}
In particular, at all widths $\Prb(F_s>0.07)\le250C_s/n$.
\end{theorem}
\begin{proof}
Fix the initial state and let $B_t$ be the ideal bit at time $t$. Let $D_x(t)$ indicate an error at gate $x$ at time $t$.

\emph{The error recursion.} If $B_t=1$, the ideal next output is $0$, and before its own
flip a NAND gate errs exactly when at least one input is in error. If $B_t=0$, the ideal
next output is $1$, and it errs exactly when both inputs are in error. Define $e_0=0$ and
\begin{equation}\label{eq:treerec}
 e_{t+1}=\epsilon+(1-2\epsilon)g_t(e_t),\qquad
 g_t(e)=\begin{cases}1-(1-e)^2,&B_t=1,\\ e^2,&B_t=0.\end{cases}
\end{equation}
Condition on a wiring for which the nodes in the history of $i$ are distinct. The errors
at the two children of any node depend on disjoint sets of gate flips, so they are
independent. Induction up the tree gives $\mathbb P(D_i(s)=1)=e_s$.

\emph{The recursion stays small.} We claim that $e_t\le a$ when $B_t=1$ and $e_t\le b$ when
$B_t=0$, where $a=11/2000$ and $b=2/125$. This holds at $t=0$. The right side of
\eqref{eq:treerec} equals $g_t+\epsilon(1-2g_t)$, which increases with $\epsilon$ while
$g_t<1/2$, and $g_t$ increases with $e$. It therefore suffices to check $\epsilon=1/200$:
\[
 \tfrac1{200}+\tfrac{99}{100}(2a-a^2)=0.01586\ldots<b,\qquad
 \tfrac1{200}+\tfrac{99}{100}\,b^2=0.00525\ldots<a .
\]
Hence $e_t\le b=0.016$ for all $t$.

\emph{Choosing the labels before the noise.} Let $S$ be the largest positive integer for which $250C_S\le n$. If none exists, any labels suffice. Otherwise $n\ge2$. For each gate, pair it with any distinct gate in Lemma~\ref{lem:histories}. Its own depth-$S$ history has a repeated gate with probability at most $C_S/n$. By averaging over labels, some single wiring has at most $C_S$ such roots. Fix it. At every depth $s\le S$, all but at most $n/250$ roots still have distinct histories, since truncating a tree cannot introduce repeats. This selection uses only the wiring. The recursion therefore gives, uniformly in the initial bit and the allowed noise rate,
\[
 \E F_s\le 0.016+1/250=0.020 .
\]

\emph{Concentration for the fixed wiring.} The $ns$ independent gate flips up to time $s$ determine $F_s$. Changing just one flip at time $u$ can change at most $2^{s-u}$ final bits, since each gate supplies two branches. Thus the sum of squared bounds on the individual changes in $F_s$ is at most
\[
 \sum_{u=1}^s n(2^{s-u}/n)^2=\frac{4^s-1}{3n}.
\]
The bounded differences inequality \cite{McD} gives \eqref{eq:strong} with deviation $0.07-0.020=0.05$. For $n\ge250C_s$, use $\exp(-x)\le1/x$ and $200(4^s-1)/3\le250C_s$. At smaller widths $250C_s/n>1$.
\end{proof}

\begin{corollary}[Opposite limits for the same rotation]\label{cor:dependence}
At $\epsilon=1/200$, $\Delta=7/100$ and $s=100$, from either homogeneous initial state, the failure probability tends to one in the family of Theorem~\ref{thm:family} and to zero in the family of Theorem~\ref{thm:goodlabels}.
\end{corollary}
\begin{proof}
Apply Corollary~\ref{cor:memory} and \eqref{eq:strong} at $s=100$.
\end{proof}

At $s=100$ the sufficient threshold $250C_s$ in \eqref{eq:strong} is about $2.61\times10^{66}$ gates. For comparison, with one randomly chosen admissible labeling of 4,096 gates at $\epsilon=0.005$, none of 200 trials from each initial bit crossed $7\%$ through step 100. The largest observed error fraction was $106/4096$. This finite simulation (seed 1956, accompanying script) gives no asymptotic guarantee.

\subsection{Sparsity of small sets}
To control errors over long times, we need one pair of branch permutations that limits how many connections can lie inside any small set of gates.
As in Section~2.4, let $\alpha\colon[n]\to E_\ell$ and $\beta\colon[n]\to O_\ell$ be independent
uniform random bijections, $p=\alpha^{-1}R\alpha$ and $q=\beta^{-1}R\beta$. For $H\subseteq[n]$ put
\[
 e(H)=\#\{x\in H:p(x)\in H\}+\#\{x\in H:q(x)\in H\}.
\]

\begin{lemma}[Small sets of gates are sparse]\label{lem:sparse}
Let $n\ge2^{306}$, $\kappa=2^{-43}$ and $\theta=2^{-79}$. With probability greater than $3/4$, every $H\subseteq[n]$ with $\theta n\le |H|\le\kappa n$ satisfies $e(H)<9|H|/8$.
\end{lemma}

\begin{proof}
Fix $H$ with $|H|=h$. The set $K=\alpha(H)$ is a uniform random $h$-subset of $E_\ell$, and
$p(x)\in H$ exactly when $R\alpha(x)\in K$. Decompose $K$ into the full $R$-orbits it contains
and maximal arcs of the remaining orbits. If there are $c_1$ arcs, then
$\#\{x\in H:p(x)\in H\}=h-c_1$.

The same decomposition applies to $\beta(H)$. A violation requires at least $9h/8$ internal edges and therefore at most $7h/8$ arcs in total. For $0<z\le1$,
$\sum_{j\le b}\binom mj\le z^{-b}(1+z)^m\le z^{-b}e^{mz}$.
With $z=7h/(16n)$ and $m=2n$, the start sets therefore have at most
$(16en/(7h))^{7h/8}\le6^h(n/h)^{7h/8}$ choices. In each parity class order the starts lexicographically and record the partial sums of the positive arc lengths as a subset of $[h]$. The two lists therefore have at most $4^h$ choices. Per class, full-length orbits have at most $(en/h)^{h/\ell}$ choices by the same estimate with $z=h/n$, $m\le n/\ell$ and $b=h/\ell$. Short orbits cost at most $2^{3\sqrt n}$. Together these last two factors cost at most $2^{3h/10}$ per class, since $\ell\ge307$, $\log_2(en/h)<81$, $81/307+1/1000<3/10$ and $3\sqrt n\le h/1000$. Each ordered image pair has probability $\binom nh^{-2}$ for fixed $H$. Summing over the $\binom nh$ sets cancels one denominator. The expected number of violations at size $h$ is at most
\[
 \left(24\cdot2^{3/5}(h/n)^{1/8}\right)^h\le(9/10)^h.
\]
Summing the geometric series over $h\ge\theta n$ gives less than $1/4$.
\end{proof}

\subsection{Logarithmic width at the proposed error rate}
\label{sec:rate}
We divide time into blocks and estimate the conditional probabilities of errors caused by the starting state of a block. The deterministic estimate below controls their largest weighted values over time. At the end of each block we test the expected error fraction over the next 30 steps.

\begin{theorem}[The proposed gate error rate]\label{thm:rate}
There are absolute $c>0$ and $n_0$ such that for each $n=2^{\ell-1}\ge n_0$ a single admissible labeling of \eqref{eq:rotation} satisfies, for both homogeneous starts, every $0<\epsilon\le1/200$ and every $s\ge1$,
\[
 \Prb\{\max_{1\le t\le s} F_t>7/100\}\le s e^{-cn}.
\]
In particular a width $O(\log(s/\eta))$ suffices for $0<\eta\le1/2$. Appendix~\ref{app:bound} gives an explicit coefficient of $2^{309}$.
\end{theorem}

Use the following fixed parameters, with time measured in individual NAND steps:
\[
 H=50,\quad L=30,\quad T=H+L=80,\quad B=2^{-57},\quad d=B/2048,\quad
 \lambda=11/10,\quad \tau=0.004 .
\]
Use $\kappa,\theta$ from Lemma~\ref{lem:sparse}. Take $n\ge2^{306}$ and fix labels satisfying that lemma with at most $dn$ roots having repeated vertices in their depth-$T$ histories. Indeed Lemma~\ref{lem:histories} bounds the expected number of such roots by $C_T$, and $4C_T\le dn$. Markov's inequality and a union bound give simultaneous existence. These labels depend on neither the horizon nor the error rate.

\paragraph{A deterministic recursion.}
Write $f(z)=\epsilon+(1-2\epsilon)z$. Starting in the ideal-one phase, propagate a vector of numbers in $[0,1]$ by applying
\[
 f(a+b-ab)\quad\text{at even times},\qquad f(ab)\quad\text{at odd times}
\]
to the two parent values to obtain the next value. Denote the resulting vector after $t$ steps by $P_t(z)$ for initial vector $z$. These maps are increasing. A change at one input changes the output by at most the magnitude of the change. Thus $P_t$ is $2^t$-Lipschitz in the sum norm. For a deterministic initial error set (identified with its indicator), its entries equal the actual marginal error probabilities at roots with distinct histories, by the tree argument of Theorem~\ref{thm:goodlabels}. At other roots this recursion is just a numerical map. Write $b_t=P_t(0)$, constant across gates. Its entries are at most $0.0055$ at even times and $0.016$ at odd times.

\begin{lemma}[Decay of the excess over the reset recursion]\label{lem:peak}
Let $z$ be any initial indicator and set $r_t=P_t(z)-b_t$. If $\|r_L\|_1\le Bn/60$, then
\[
 \|r_t\|_1\le 3Bn\quad(L\le t\le T),\qquad \|r_T\|_1\le Bn/117 .
\]
\end{lemma}
\begin{proof}
All excesses are nonnegative. From even to odd times the new excess is at most the sum of the parent excesses. From odd to even times, writing $a,b$ for parent excesses and $r'$ for the new excess, we have
\[
 r'\le ab+0.016(a+b)\le (a-\tau)_+ +0.020(a+b).
\]
Indeed $ab\le(a-\tau)_++\tau b$. The same estimate holds with $a,b$ interchanged.

For a prefix ending at even $m\in[L,T]$, take the following maxima separately at each gate $i$, with empty maximum zero:
\[
 X_i=\max_{L\le t\le m,\ t\ {\rm even}}\lambda^{t-L}r_t(i),\qquad
 Z_i=\max_{L<t<m,\ t\ {\rm odd}}\lambda^{t-L}r_t(i),\qquad
 Y_i=\max_{L<t<m,\ t\ {\rm odd}}\lambda^{t-L}(r_t(i)-\tau)_+ .
\]
Use $X,Y,Z$ for the respective sums and $I=\|r_L\|_1$. Each gate has two outgoing edges, hence $Y\le Z\le2\lambda X$. Consider the weighted edge sum over the two branch permutations, counting multiplicities:
\[
 E=\sum_{i\to j}\bigl(\min(X_i,Y_j)+\min(Y_i,X_j)\bigr).
\]
For the two edges into $j$, the first terms sum to at least $Y_j/\lambda$, by taking a time attaining $Y_j$ and using the even-to-odd bound. For a maximum $X_j$ attained after $L$, with parents $i,k$, each of $Y_i,Y_k$ is at least $X_j/\lambda-0.020(Z_i+Z_k)$ by the odd-to-even bound. Taking the minimum with $X_j$ preserves this lower bound. For maxima at $L$ we charge the initial value instead. Summation gives
\begin{equation}\label{eq:lowerpeak}
 E\ge Y/\lambda+2(X-I)/\lambda-4(0.020)Z
 \ge Y/\lambda+2(X-I)/\lambda-0.176X.
\end{equation}

For an upper bound suppose first that $2750X\le\kappa n$. At height $u>0$ let $A,D$ be the strict upper level sets of $X_i,Y_i$. Since $Y_i>0$ implies $Z_i>\tau$, we have $4|D|\le4Z/\tau\le2200X\le\kappa n$. We claim the number of edges from $A$ to $D$ plus those from $D$ to $A$ is at most
\[
 \tfrac98(|A|+|D|)+4\theta n.
\]
If $|A\cup D|>\kappa n$, at most $4|D|$ edges can be counted, since each gate has two incoming and two outgoing branches. Otherwise bound the count by $e(A\cup D)+e(A\cap D)$. An edge counted twice has both endpoints in the intersection. Apply Lemma~\ref{lem:sparse} to each set in range and $e(U)\le2|U|$ below that range. Integrate from $0$ to $\lambda^T$, using $\min(a,b)=\int_0^\infty {\bf1}_{u<a}{\bf1}_{u<b}\,du$. This yields
\begin{equation}\label{eq:upperpeak}
 E\le\tfrac98(X+Y)+A_*,\qquad A_*=4\theta n\lambda^T.
\end{equation}
Combining \eqref{eq:lowerpeak} and \eqref{eq:upperpeak} with $Y\le2.2X$ yields
\[
 (2/\lambda+2-(9/8)(1+2\lambda)-0.176)X\le2I/\lambda+A_* .
\]
The coefficient on the left exceeds $0.04$ and $A_*<Bn/500$, so $X\le Bn$. To justify the support assumption at each prefix, start with $X=I$. Extending a prefix by two steps increases $X$ by at most $4\lambda^2$ times its previous value, by the two-step sum-norm bound. Thus before applying the estimate again we have $2750X\le2750(1+4\lambda^2)Bn<\kappa n$. This proves the induction. Now $Z\le2.2X$ covers odd times, and $\lambda^{T-L}>117$ proves the terminal estimate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rate}]
For a deterministic error state $x$ in the ideal-one phase, let $X_j$ be the state after $j$ steps and define the exact forecast
\[
 Q_j(x)=\mathbb E_x |X_j|/n,\qquad \bar P_j(x)=n^{-1}\sum_i P_j(x)_i.
\]
In particular $Q_0(x)=|x|/n$. The forecast averages the actual network over fresh faults. For $0\le j\le T$, the tree calculation at every good root and the trivial bound at every other root give
\begin{equation}\label{eq:forecast}
 |Q_j(x)-\bar P_j(x)|\le d.
\end{equation}
We use the exact forecast because, for even $H$, conditioning gives $\mathbb E_x Q_j(X_H)=Q_{H+j}(x)$ without any assumption about overlaps among histories.

\emph{Concentration.} Changing one bit can change at most two bits in the next step under the same faults. Thus $Q_j$ is $2^j/n$-Lipschitz in Hamming distance. For $h+j\le T$, changing one of the $hn$ independent gate faults in $Q_j(X_h)$ changes the result by at most $2^{h+j}/n$. The same estimate applies to either initial phase whenever $X_h$ is in the ideal-one phase, and to the count at any phase when $j=0$. For $a=B/256$, an upward deviation by $a$ has probability at most
\begin{equation}\label{eq:rolltail}
 \exp\{-a^2 n/(8T\, 2^{2T})\}\le \exp(-2^{-300}n).
\end{equation}
Indeed the bounded-differences inequality gives the stronger exponent $2a^2n/(T\,2^{2T})$ for $h>0$, and for $h=0$ the variable is deterministic. The estimates hold conditionally on the entire past at the start of the interval.

\emph{The boundary condition.} Call $x$ good if
\begin{equation}\label{eq:goodboundary}
 Q_j(x)\le0.03\quad(0\le j<L),\qquad Q_L(x)\le b_L+B/64 .
\end{equation}
All boundaries have ideal bit one. We advance $H=50$ steps at a time. For a good $x$, monotonicity and \eqref{eq:forecast} give $\|r_L\|_1/n\le B/64+d\le B/60$. Hence Lemma~\ref{lem:peak} applies. For $L\le j\le T$, $Q_j(x)\le0.016+3B+d$. Together with the short forecasts in \eqref{eq:goodboundary}, this leaves more than $a$ of slack below $0.07$ at each of the next $H$ steps.

For $0\le j<L$, the mean of the next boundary's $j$-step forecast is $Q_{H+j}(x)\le0.016+3B+d<0.03-a$. For the last forecast the terminal estimate gives
\[
 \mathbb E_x Q_L(X_H)=Q_T(x)\le b_T+B/117+d.
\]
The scalar OR map has derivative at most $2$, and the AND map has derivative at most $0.032$ on $[0,0.016]$. Starting with $b_H\le0.0055$ instead of zero and applying $L/2$ pairs gives
\[
 b_T-b_L\le0.0055(0.064)^{15}<B/1000,\qquad
 B/1000+B/117+d+a<B/64.
\]
Thus \eqref{eq:rolltail} controls each of the $L+1$ boundary tests and each of the $H$ readouts. The forecasts are functions of the present state. Evaluating them in the proof reveals no future faults.

\emph{Initialization and iteration.} An initial ideal one gives the empty error set, which is good by \eqref{eq:forecast}. For an initial ideal zero take the first boundary after one step. Its errors are independent with probability $\epsilon$. Averaging each forecast over this step amounts to running $j+1$ steps from the original homogeneous state. At good roots the scalar recursion now starts at $\epsilon$ in the ideal-one phase. Since $\epsilon\le0.0055$, the same scalar bounds and the same $15$-pair contraction apply. Exceptional roots cost at most $d$, since $L+1\le T$. Thus every initial test has margin at least $a$ and \eqref{eq:rolltail} applies. The test at $j=0$ also protects that first readout.

Complete any partial final block using fresh faults. Charge the first failure either to initialization or to a block entered at a good boundary. Conditional on any such past, the block failure probability is at most $(H+L+1)e^{-2^{-300}n}$. A union bound gives at most $112s e^{-2^{-300}n}\le s e^{-2^{-301}n}$ for $n\ge2^{306}$. This proves the theorem. Appendix~\ref{app:bound} gives the width calculation.
\end{proof}

\begin{corollary}\label{cor:target}
At $\epsilon=0.005$ and $\Delta=0.07$, the validity of the logarithmic-width assertion with phase-aware readout depends on the correspondence.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:rate} through step $2s$ and use the even failure time in Theorem~\ref{thm:family} for the other family.
\end{proof}

\subsection{How close can one get to the constant 500?}
Here $N=2n$ counts both branches, logarithms are natural, $\epsilon=1/200$, and $\Delta=7/100$. We distinguish the asymptotic assertion of Theorem~\ref{thm:rate} from a quantitative assertion at a specified horizon.

\begin{theorem}[Finite-horizon bound, computer-assisted]\label{thm:500}
For every $0<\eta\le1/2$ and $1\le s\le100$, a width $N\le500\log(s/\eta)$ and admissible labels exist for which the probability of exceeding the threshold at any of the first $s$ NAND steps is at most $\eta$, from either homogeneous state. The same width bound holds for the first $s$ even readouts when $1\le s\le50$, with $s$ counting readouts.
\end{theorem}

\begin{proof}
Choose the largest power of four $n\le250\log(s/\eta)$. Then $n\ge64$,
$n>62.5\log(s/\eta)$ and $\ell=1+\log_2 n$ is odd. It suffices to bound each requested marginal by $e^{-0.016n}<\eta/s$, or directly by $\eta/s$. We construct independent groups and bound their exponential moments. The independence is across groups at a given time, never across readouts.

\paragraph{Realizing the rotation.}
The complement bijection matches the two parity classes orbit by orbit. Take $r$ full cycles from each class, for $r=12,13$ or $16$. Arrange the $r\ell$ gates as $\ell$ layers indexed cyclically, each containing $r$ gates. Each branch advances one layer. Its internal permutation on the first $\ell-1$ transitions is $P$ for one branch and $Q$ for the other. On the closing transition use $P^{1-\ell}$ and $Q^{1-\ell}$ respectively. Each branch returns after $\ell$ steps, and no gate returns earlier because the layer advances. Thus each branch consists of exactly $r$ cycles of length $\ell$. Label each such cycle by a distinct rotation orbit in the appropriate parity class, in cyclic order. Use complement pairs on all unused cycles.

At any fixed time, the $r$-gate vectors in distinct layers depend on disjoint sets of gate-time noise variables. Indeed, tracing back $k$ steps subtracts $k$ from the layer index, preserving distinctness even after a wrap. The unused paired gates likewise have independent error indicators with parameter $q_t$ from \eqref{eq:prob}.

\paragraph{The finite calculation.}
For an error mask $x\subseteq\{0,\ldots,r-1\}$, send it to $Px\cup Qx$ or $Px\cap Qx$ according to the phase, substituting the closing permutations when needed. Then apply the two-coordinate update
\[
 (a,b)\longmapsto ((199a+b)/200,(a+199b)/200)
\]
to masses of masks differing at one bit, once in each coordinate. This gives the exact transition law. The permutations in image order are
\begin{center}\small
\begin{tabular}{cl}
\toprule
$r$ & $P$ on the first line and $Q$ on the second\\
\midrule
12 & $(2,1,10,5,7,9,3,6,4,11,8,0)$\\
 & $(5,6,7,11,8,10,2,9,1,3,0,4)$\\
13 & $(2,1,10,5,7,9,3,6,4,11,8,0,12)$\\
 & $(5,6,7,12,8,10,2,9,1,3,0,11,4)$\\
16 & $(2,1,10,7,14,5,11,9,3,6,4,13,8,0,15,12)$\\
 & $(14,6,8,5,9,10,12,2,7,13,1,3,0,11,4,15)$\\
\bottomrule
\end{tabular}
\end{center}
Let $z=3/2$ and $M_r(\ell)$ be the larger of the two layer-averaged values of $\E z^{|x|}$ from an empty error set in the ideal-one phase at times 100 and 101. For $\ell=9$ use times 60 and 61. These two tests suffice. For any shorter run ending in a given phase, prepend enough steps to match the test ending in that phase, keeping the terminal layer fixed. At the start of the common suffix the longer run has an error set containing the empty set. To preserve inclusion in the suffix, use a common uniform at each gate and declare an error if it is below $\epsilon+(1-2\epsilon)g$, where $g$ is the noiseless error indicator. This has the required transition law and is increasing in $g$, proving domination for either starting bit. By the arithmetic-geometric mean inequality the product of layer moments in a group is at most $M_r(\ell)^\ell$.

The following upper bounds are certified by the integer programs in the accompanying archive. Define $J=\{67\}\cup\{199+198j:0\le j\le9\}$.
\begin{center}\small
\begin{tabular}{lcc}
\toprule
Odd length & $r$ & Upper bound\\
\midrule
$9$ &12 &1.161402\\
$9$ &16 &1.180066\\
$11\le\ell\le37$ &13 &1.182\\
$11\le\ell\le37$ or $\ell\in J$ &16 &1.177\\
$\ell\ge39$, $\ell\notin J$ &13 &1.172\\
\bottomrule
\end{tabular}
\end{center}
For reproducibility, probability masses and terminal weights are scaled by $2^{44}$. Round each division by 200 upward. All operators are nonnegative, so this gives upper bounds. The checker propagates the mass forward to the last closing transition and the terminal weight backward through the ordinary suffix. At the closing transition it applies the noise operator to the weight (the matrix is symmetric), then evaluates it at the noiseless successor of each mask. With no closing transition it takes the ordinary final moment. Divide the dot product by $2^{88}$ and round upward to millionths before averaging, again rounding up. In scaled units total forward mass is at most $2^{44}+102\cdot16\cdot2^{16}$ and each backward weight at most $2^{44}(3/2)^{16}+102\cdot16$. These bounds keep the noise numerators below $2^{64}$ and the dot products multiplied by $10^6$ below $2^{128}$.

For $r=13$ both permutations have order dividing 99. Check all odd lengths from 11 to 297. At lengths $\ell\ge101$ a path crosses the closing transition at most once. At each test time $t$ precisely $t$ of the $\ell$ starts see it, once in each possible position. Increasing $\ell$ by 198 leaves these terms unchanged and adds only ordinary terms, each bounded by 1.162. Thus the average at longer lengths is bounded by a convex combination. The only exceptional representative above 100 needing further attention is 199, with bound 1.219. At $\ell\ge2179$ in that class, $1.162+199(1.219-1.162)/\ell<1.172$. The intervening cases are in $J$.

\paragraph{Packing and the tail.}
Let $X$ count erroneous gates at the requested time. At $11\le\ell\le37$ let $f$ be the number of full cycles in one parity class. Take $a\in\{0,\ldots,15\}$ with $13a\equiv f\pmod {16}$ and use $a$ groups of size 13 and $(f-13a)/16$ of size 16. The counts are nonnegative, the 13-gate layers use at most $0.3n$ gates, and at most $n/700$ gates are left over. These fourteen checks use $F(1)=1$ and $F(j)=2^{j-1}-\sum_{i\mid j,\,i<j}F(i)$ for odd $j$, with $f=F(\ell)/\ell$. Repeating an odd-length word an odd number of times preserves parity. The script \texttt{validate.py} lists the counts.
For $\ell\ge39$, pack only groups of size 16 if $\ell\in J$ and only size 13 otherwise. At most $2^{\lfloor\ell/3\rfloor}+15\ell<n/10^5$ gates remain, by summing the short periods in one parity class. For the unused gates $\log(1+q_t/2)<0.2$ through time 100. Consequently
\[
 \frac{\log\E z^X}{n}\le
 \max\{0.7(0.0102)+0.3(0.013)+0.2/700,\
 0.01225+0.2/10^5\}<0.0123 .
\]
Here $\log(1.177)/16<0.0102$, $\log(1.182)/13<0.013$, and $\log(1.172)/13<0.01225$. Markov's inequality now gives the claimed marginal since $0.07\log z-0.0123>0.016$.

\paragraph{The two smallest widths.}
When $n=256$ we have $s/\eta<e^{4.096}<62$, hence $s\le30$ and at most 60 NAND steps are required. The 28 full cycles in each class give one group each of sizes 12 and 16, leaving four gates. The moment satisfies
\[
 \E z^X\le(1.161402\cdot1.180066)^9(1+q_{60}/2)^4<26.201 .
\]
A direct Markov estimate loses too much here. At the last step every conditional error probability is at least $1/200$, independently given the past, so $X$ dominates $Y\sim\operatorname{Bin}(256,1/200)$. The first three binomial masses give $\E z^{\min(Y,3)}>1.79$. Subtract the capped moment before bounding the tail:
\[
 \Prb(X\ge18)\le\frac{26.201-1.79}{z^{18}-z^3}<0.01656<e^{-4.096}<\eta/s .
\]
For $n=64$, $s/\eta<e^{1.024}<2.8$ forces $s=1$. Through either of the first two steps the marginal expected count is at most $3n/200$ by a union bound on two input flips and one output flip. Thus $\Prb(X\ge5)\le0.192<\eta$. A union bound over the requested times completes the proof.
\end{proof}

\begin{remark}[A limitation of independent layers]
There is a quantitative obstruction to extending this construction. Suppose every terminal bit travels through a succession of layers of at most $r$ gates, each fed entirely by the preceding layer on its path. Include the leftover paired gates as layers of size one. Define
\[
 \omega_r=200^{-r}\sum_{j=0}^r \binom rj 199^{\min(j,r-j)}.
\]
If both initial bits meet the threshold at time $s$ with failure probability at most $\eta<1/2$, then
\begin{equation}\label{eq:layerlimit}
 (1-\omega_r)^s\ge (1-\Delta)(1-2\eta)-\Delta.
\end{equation}
Indeed, two noiseless output masks at distance $k\le r$ give noisy laws with overlap (sum of pointwise minima) equal to $\omega_k$. Coordinates on which they agree factor out. On the others, interchange bit values so the two masks are opposite constant words. Summing by weight gives the formula. Discarding coordinates can only increase overlap, hence $\omega_k\ge\omega_r$. Couple the next layer using the common mass of the two laws, and keep identical states together thereafter. For each terminal bit the difference between its two probabilities of being one is therefore at most $(1-\omega_r)^s$. Averaging over all bits gives the same upper bound on the difference of expected excitation fractions. For the intended high output the expected fraction is at least $(1-\Delta)(1-\eta)$, and for the intended low output it is at most $\Delta(1-\eta)+\eta$. Subtracting proves \eqref{eq:layerlimit}.
At $r=16$, $\omega_{16}>4.87\times10^{-15}$. With $\Delta=0.07$ and $\eta=1/4$, \eqref{eq:layerlimit} fails by $s=2\times10^{14}$, irrespective of the number of parallel groups. Corollary~\ref{cor:layers} shows why increasing the layer sizes alone cannot give the desired order of growth.
\end{remark}

\begin{theorem}[A necessary constant, computer-assisted]\label{thm:necessary}
If $N\le C\log(s/\eta)$ works for every horizon and all sufficiently small tolerances at the proposed rate and threshold, with both initial states and power-of-two bundle widths $N=2n=2^\ell$, then $C\ge4/0.0363>110$. Six NAND steps suffice for this obstruction.
\end{theorem}
\begin{proof}
Write $p_j=(1-0.99^j)/2$. Start at ideal zero, so the error rules alternate AND, OR, beginning with AND. Let $r$ be the fraction of gates whose two inputs coincide in source. The following comparison holds uniformly over the wiring.

Through step five, keep just the first parent at each OR. At an AND with distinct parents replace its noiseless error by zero, and at a repeated parent keep that parent. Use the monotone threshold coupling. These changes can only decrease errors. The retained paths are disjoint in space-time because the first branch is a permutation. At step five the resulting bits are independent, with probabilities $p_j$ for lengths $j=1,3,5$ since the last reset, counting the reset gate itself. Exactly $rn$ paths have length at least three. At least $(2r-1)_+n$ have length five, by intersecting the duplicated targets with their two-step permutation image. By further thinning, take proportions
\[
 1-r,\quad \min(r,1-r),\quad (2r-1)_+
\]
at probabilities $p_1,p_3,p_5$, respectively. At step six use the full OR and fresh independent flips of probability $p_1$. The resulting count is stochastically dominated by the actual count. We may represent this final transition by XOR after the ordered comparison has been made.

Let $P$ denote the product law of the thinned bits and final flips. Under a new product law $Q$ give all bits probability $x$ and all flips probability $y$, where
\[
 m=0.05855,\qquad y=0.013,\qquad x=\frac{m}{1+(1-m)(1-r)}.
\]
Since $x\le m$, the expected OR fraction $x+(1-r)x(1-x)$ is at least $m$. The expected final fraction is at least $y+(1-2y)m>0.07$. A bit changes at most two outputs and a flip at most one. Bounded differences therefore gives $Q(F)=1-o(1)$ uniformly in the wiring, where $F$ denotes more than $0.07n$ errors.

For binary relative entropy $D(u\|v)=u\log(u/v)+(1-u)\log((1-u)/(1-v))$, the cost per gate is
\[
 J=(1-r)D(x\|p_1)+\min(r,1-r)D(x\|p_3)+(2r-1)_+D(x\|p_5)+D(y\|p_1).
\]
Here $J<0.0363$. To reproduce this finite check, divide $[0,1]$ into 200 equal intervals. Use the right endpoint for $x$ and the left for the three weights as a group. This increases the bound since $x>p_5$ and increasing $r$ transfers mass toward larger probabilities. For each logarithm of $v$ use $z=(v-1)/(v+1)$ and sum $2z^{2j+1}/(2j+1)$ for $0\le j<48$, adding $2|z|^{97}/(97(1-z^2))$ for an upper bound. The largest rational upper bound is below $0.036162$ (interval starting at $1/2$). The archive includes \texttt{horizons.py}.

The log-sum inequality on the partition $F,F^c$ gives
$nJ\ge Q(F)\log(1/P(F))-\log 2$. Hence actual failure has probability at least $\exp(-(0.0363+o(1))n)$. For any $a>0.0363$ and large power of two $k$, choose $\eta=e^{-ak}$. No gate width $n\le k$ works, by uniformity above a fixed cutoff and positive failure probability at the finitely many smaller widths. Since $k$ and $n$ are powers of two, $n>k$ forces $n\ge2k$. Counting both branches gives $N=2n\ge4k$, so $4k\le C(ak+\log 6)$, with $\log 3$ for even readouts. Let $k\to\infty$ and $a\downarrow0.0363$.
\end{proof}

\begin{corollary}[Synchronized layers cannot achieve logarithmic width]\label{cor:layers}
Fix $\epsilon=1/200$, $\Delta=0.07$ and $\eta=1/4$. Suppose all but $o(n)$ gates partition into disjoint groups, each with $\ell$ cyclic layers. In each group both branches send every gate in a layer into the next layer of that group. Even if the layer permutations and group sizes vary with the width, success at time $s$ for both starting bits requires
\[
 N\ge \left(\frac{2}{\log 2\,\log(100/\sqrt{199})}-o(1)\right)
 \log s\,\log\log s
 \qquad(s\to\infty).
\]
\end{corollary}
\begin{proof}
First $n\to\infty$, since \eqref{eq:layerlimit} applies to the whole network with $r=n$ and $\omega_n>0$. Within each group, either branch injects one layer into the next. Going around the cycle forces equal sizes. Each layer therefore has at most $r=\lfloor n/\ell\rfloor$ gates. The two expected excitation fractions at time $s$ must differ by at least $0.395$. Each exceptional gate contributes at most $1/n$ to this difference. Applying the coupling behind \eqref{eq:layerlimit} to the other gates gives
\[
 0.395\le o(1)+(1-\omega_r)^s\le o(1)+e^{-s\omega_r}.
\]
Consequently $s\omega_r$ stays bounded. The central binomial coefficient is at least $2^r/(r+1)$, so a single term gives
\[
 \omega_r\ge\frac{1}{\sqrt{199}(r+1)}
 \left(\frac{\sqrt{199}}{100}\right)^r .
\]
Taking logarithms gives $\log s\le r\log(100/\sqrt{199})+\log(r+1)+O(1)$. Thus $r\to\infty$ and $r\ge(1-o(1))\log s/\log(100/\sqrt{199})$. Since $n\ge r$ and $\ell=1+\log_2 n$, we have $\ell\ge(\log\log s)/\log 2-O(1)$. Now $N=2n\ge2r\ell$ proves the claim.
\end{proof}

The construction of Theorem~\ref{thm:500} has precisely this synchronization, with only short orbits left over. A general admissible labeling need not give the two branch permutations a common layer index. The obstruction is therefore compatible with Theorem~\ref{thm:rate}.

\section{A separate universal obstruction to fixed three-layer wiring}
We now study a separate three-layer circuit. It consists of an executive followed by a two-layer restorer. It does not assume the cyclic rotation. The circuit has $n$ gates at each of three successive NAND layers. Its two external input bundles of length $n$ feed the executive through bijections $a,b$; the executive's output is duplicated, with branches feeding the first restorer layer via bijections $p,q$; the second layer's output is duplicated and feeds the final layer via bijections $r,t$. Every bijection is fixed in advance. This is the parity-preserving interpretation of the architecture with an executive (Fig.~34) followed by two consecutive restoring stages (Fig.~37, Section 10.5.1). In fact the two restorer permutations need not preserve parity: any bijective routing of two branches per gate creates a 2-regular bipartite multigraph between consecutive layers. Every component is an even alternating cycle (a double edge counts as a cycle of length two). Alternating its edge colors decomposes the routing into two perfect matchings, hence into two bijections of precisely the form above. The next lemma explains the consequence for expansion. For every $h$ some $h$ sources have at most $h+1$ neighbors, since $|pS\cup qS|=2h-|pS\cap qS|$ and the argument of \eqref{eq:overlap} works for $|S|=h$. Thus even a randomly chosen wiring, once fixed, cannot guarantee a vertex expansion factor bounded away from one for all growing sets up to half the width. Higher-degree expander constructions avoid this cycle constraint.

\subsection{Noiseless obstruction}
For a permutation $\sigma$ and set $S\subseteq[n]$, let $\sigma S=\{\sigma(i):i\in S\}$.
\begin{lemma}[A set with at most one exit]\label{lem:oneexit}
For every permutation $\sigma$ of $[n]$ and every integer $0\le h\le n$, there is a set $S$ of size $h$ such that
\[
 \#\{x\in S:\sigma(x)\notin S\}\le1.
\]
\end{lemma}
\begin{proof}
Start with the empty set. If the current set $S$ has a unique exit $x$, add $\sigma(x)$. Every old member then maps into the enlarged set, so at most the new member can be an exit. If there is no exit, add any missing member; again at most that member can be an exit. Repeat until size $h$ is reached.
\end{proof}
\begin{theorem}[Universal noiseless lower bound]\label{thm:noiseless}
For any six fixed branch bijections and any $k$ with $0\le2k\le n$, there are input bundles $x,y$ each with exactly $k$ zeros such that the noiseless final output has at least $2k-1$ ones (trivial when $k=0$).
\end{theorem}
\begin{proof}
Choose $S$ of size $2k$ by Lemma~\ref{lem:oneexit} for $\sigma=q^{-1}p$. For all but at most one $x\in S$, $q^{-1}p(x)\in S$, and then $p(x)$ lies in both $pS$ and $qS$. By injectivity of $p$,
\begin{equation}\label{eq:overlap}
 |pS\cap qS|\ge 2k-1.
\end{equation}
Partition $S=A\sqcup B$ into $k$-element sets. Place zeros in the first external input precisely at $a^{-1}A$, and in the second precisely at $b^{-1}B$. The executive is therefore one on exactly $S$, as NAND gives one if either input is zero. The first restorative layer is zero on exactly $T=pS\cap qS$. The final layer is one on $rT\cup tT$, whose cardinality is at least $|T|$. Apply \eqref{eq:overlap}.
\end{proof}
Both external bundles represent logical one when $k/n<0.07$. For $k$ just below $0.07n$ and sufficiently large $n$, Theorem~\ref{thm:noiseless} ensures that the final output is not a valid zero even with perfect gates.

\subsection{Robustness to noise}
For Boolean vectors $u,v$, denote their Hamming distance by $d(u,v)$. A single erroneous bit at the input to a restorative layer affects at most two receiving gates, because it supplies two branches. Thus the distance between noiseless outputs of the same restorative layer on $u,v$ is at most $2d(u,v)$: any gate with unchanged incoming bits has unchanged NAND output, and the affected gate set is contained in the union of the two images of the erroneous-coordinate set.

\begin{theorem}[Deterministic noisy lower bound]\label{thm:noisy}
For the inputs selected in Theorem~\ref{thm:noiseless}, if the numbers of output flips at successive layers are $F_1,F_2,F_3$, the number of actual final ones is at least
\begin{equation}\label{eq:NOISE}
 2k-1-4F_1-2F_2-F_3.
\end{equation}
The bound holds for every pattern of flips, without probabilistic assumptions.
\end{theorem}
\begin{proof}
The executive output differs from its noiseless counterpart in $F_1$ coordinates. The first restorer's output differs from its noiseless counterpart in at most $2F_1+F_2$ coordinates, by the Lipschitz bound and the Hamming triangle inequality. The final distance is at most $2(2F_1+F_2)+F_3$. Each distance unit can reduce the number of ones by at most one. Use Theorem~\ref{thm:noiseless}.
\end{proof}

\begin{corollary}[20,000 gates per layer]\label{cor:20k}
For every fixed wiring of this circuit with $n=20,000$, there are two valid one-encodings, each with 18,601 ones (93.005\%), for which the final output has more than 1,400 ones with probability exceeding
\begin{equation}\label{eq:large}
 1-2.01\cdot10^{-14}
\end{equation}
under independent gate flips of probability $\epsilon=0.005$.
\end{corollary}
\begin{proof}
Take $k=1399$, so each input has $n-k=18,601$ ones, and both represent one strictly above 93\%. The intended NAND output is zero. On the event $F_1,F_2,F_3\le190$, the final output has at least
\[
 2(1399)-1-(4+2+1)190=1467
\]
ones, strictly greater than 1400. For each layer $F_i\sim\operatorname{Bin}(20000,1/200)$. Markov's inequality on $2^{F_i}$ yields
\[
 \Prb(F_i\ge191)\le\frac{\E 2^{F_i}}{2^{191}}
 =\frac{(201/200)^{20000}}{2^{191}}.
\]
By the union bound, the complement of the specified event has probability at most
\begin{align*}
 3\frac{(201/200)^{20000}}{2^{191}}
 &=2.0027521796\ldots\times10^{-14}\\
 &<2.01\times10^{-14}.
\end{align*}
The strict comparison can be made with integers by multiplying through by $200^{20000}2^{191}10^{16}$.
\end{proof}

\begin{corollary}[Asymptotic obstruction]\label{cor:asymptotic}
For any sequence of such fixed wirings of growing width $n$ at $\epsilon=0.005$, there are two valid logical-one encodings such that the probability of output threshold failure tends to one.
\end{corollary}
\begin{proof}
Take $k=\lceil0.07n\rceil-1$ (for sufficiently large $n$). Then $k/n\to0.07$ strictly from below. The weak law gives $F_i/n\to0.005$ in probability for each layer. Dividing \eqref{eq:NOISE} by $n$, its lower bound converges in probability to $0.14-7(0.005)=0.105>0.07$.
\end{proof}

\section{Interpretation, prior work, and verification}
Von Neumann warned in Section~11.2 that feedback can perpetuate errors when the wiring fails to redistribute them. For odd word lengths, an admissible correspondence realizes exactly that danger. Each gate receives two copies of one bit, so its error follows the inverter recurrence of his Section~7.1. The orbit construction extends the obstruction to a family covering every width.

\paragraph{Prior work.}
Pippenger \cite[pp.~315--316]{Pipp} distinguishes success under random interconnections from success of a single wiring for all inputs. He also questions whether the permutation proposal is precise enough to refute. The independence sentence on p.~90 supplies a specific claim to test. In the context of expander-based restoration discussed by Pippenger and G\'acs \cite{Pipp,Gacs}, the restriction in Theorem~\ref{thm:rate} is important. We retain the exact cyclic rotation~\eqref{eq:rotation} and both branches of each NAND gate. Random parity-preserving conjugation gives a labeling with sparse small sets and few defective histories. That labeling stays fixed throughout the run. Han and Jonker \cite{Han} and Norman et al.\ \cite{Norman} study probabilistic multiplexing for nanoscale circuits. The latter distinguish random permutations from sampling with replacement. Our earlier preprint \cite{Hong} treats fresh random matchings. Its large-deviation rate plays no role here.

\paragraph{Quantifiers.}
Theorems~\ref{thm:family} and~\ref{thm:goodlabels} hold the rotation and physical gate pairs fixed. The correspondence determines whether arbitrary accuracy is attainable at each fixed time. Theorem~\ref{thm:rate} chooses one labeling per sufficiently large width for both homogeneous starts, every $0<\epsilon\le 0.005$ and every horizon. Corollary~\ref{cor:target} separates the families under the logarithmic width requirement. In Theorem~\ref{thm:500} the width and labeling may depend on $s$ and $\eta$. The coefficient 500 covers up to 100 NAND steps or 50 even readouts. Theorem~\ref{thm:necessary} bounds any universal coefficient from below using six steps and arbitrarily small tolerances. Corollary~\ref{cor:layers} rules out logarithmic width for the synchronized construction. Whether 500 works at all horizons for unrestricted admissible labels remains open.

For the three-layer circuit, Corollary~\ref{cor:20k} allows the input patterns to depend on the fixed wiring. It gives no failure guarantee for freshly randomized connections, homogeneous inputs or patterns constrained by an upstream circuit.

\paragraph{Formal verification.}
{\small\raggedright The Zenodo record for this paper and its proof archive is \url{https://doi.org/10.5281/zenodo.25816386}. The archive, also embedded in this PDF, contains 41 modules for Lean 4.28.0 and Mathlib v4.28.0, reproduction instructions and 179 axiom reports. Each report lists at most \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. Lean checks \texttt{exact\_tail\_comparison} by \texttt{decide} without axioms. The declarations \texttt{Memory.pair\_preserved}, \texttt{Memory.label\_dependence}, \texttt{oneExit\_exists}, \texttt{fixed\_wiring\_noisy} and \texttt{numerical\_failure} cover pairing, the polynomial comparison, the finite-set construction and deterministic error bounds. At $\epsilon=1/200$, \texttt{History.transport} computes collision-free marginals, \texttt{Splice.exactTower} proves the forecast identity and \texttt{TapeTail.forecastTail} bounds deviations. Two steps remain in the formalization of logarithmic width. First, the rotation-specific exposure and counting estimates must supply the hypotheses of \texttt{Choice.simultaneous}. Second, the nonlinear forecasts must satisfy the scaled inequalities in \texttt{Profiles.allRows}, and the resulting bounds and concentration estimates must supply all 81 tests in \texttt{Iteration.propagate}. The README details the scope of each proof. The transition certificates and validator for Theorem~\ref{thm:500} are in \texttt{certificate/}. The entropy bounds for Theorem~\ref{thm:necessary} use \texttt{horizons.py}. Both computations are external to Lean. Corollary~\ref{cor:layers} has a paper proof. The seed-1956 simulation in \texttt{simulation.py} is diagnostic.\par}

\appendix
\section{An explicit width bound for every horizon}\label{app:bound}
For $0<\eta\le1/2$, choose the smallest power of two $n$ at least
\[
 \max\bigl\{2^{306},\,2^{301}\log(2s/\eta)\bigr\}.
\]
The proof of Theorem~\ref{thm:rate} gives failure probability at most $\eta$ even through $2s$ steps. Rounding costs at most a factor two, and the two output branches cost another factor two. Since $\log(s/\eta)\ge\log 2$ and $\log(2s/\eta)\le2\log(s/\eta)$, the total width is at most $2^{309}\log(s/\eta)$.
The large constant comes from two requirements. The sparse-set estimate and the defect budget must both hold at the chosen width. In addition, the deviation used to preserve the forecast is only $2^{-65}$, and the sensitivity estimate allows $2^{80}$ descendants per fault. The resulting exponential rate is far smaller than the rate needed to deduce 500.

\medskip
{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.\par}

\end{document}